\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,hmargin=1.06in,top=0.94in,bottom=0.98in,footskip=29pt]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
  \input{glyphtounicode}
\fi
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{xcolor,microtype,tikz}
\usetikzlibrary{arrows.meta}
\usepackage{hyperref}
\hypersetup{hidelinks,
  pdfauthor={Qian Peng and Peiwei Wu},
  pdftitle={A Zero-Error Gap for Two Unicast Pairs in a Noiseless Directed Acyclic Network},
  pdfsubject={Closed capacity regions and single-edge removal in two-unicast network coding},
  pdfkeywords={two unicast pairs, network coding, zero-error capacity, vanishing average error, edge removal}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\Rzero}{\mathcal R_0}
\newcommand{\Rvan}{\mathcal R_{\mathrm{van}}}
\newcommand{\F}{\mathbb F}
\newcommand{\cP}{\mathcal P}
\newcommand{\cT}{\mathcal T}

\newcommand{\cD}{\mathcal D}
\newcommand{\keypairs}{\mathcal J}
\newcommand{\heading}[1]{\par\medskip\noindent\textbf{#1.}\enspace\ignorespaces}
\newcommand{\DOI}[2]{\href{https://doi.org/#1}{#2}}
\title{\vspace{-2.55em}\LARGE\bfseries A Zero-Error Gap for Two Unicast Pairs\\[3pt]
       in a Noiseless Directed Acyclic Network}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}\hspace{0.32em} and Peiwei Wu}
\date{December 26, 2026}

\begin{document}
\maketitle
\vspace{-1.1em}
\begin{abstract}
We construct a noiseless directed acyclic network with two independent unicast pairs in which each source can send 168 bits per use with vanishing joint average error, yet every zero-error code has sum rate at most $336-1/16$.
The network has 76 vertices and 160 edges, and the bound allows arbitrary nonlinear relays.
A single pair cannot exhibit such a gap.
The converse bounds the information two receivers can extract from a shared word.
It then lifts couplings of source projections to full messages, so that the same decoding constraints control pairs created by conditional resampling.
Adding a single edge of any positive capacity restores the corner $(168,168)$ in the closed zero-error region.
Five bits per sufficiently long block on that edge suffice.
\end{abstract}

\section{Introduction}

If two senders communicate with two different receivers, can an arbitrarily small probability of error buy a positive increase in rate even when every link is noiseless?
Each sender sees only its own message, so separate restrictions on the two message sets retain a Cartesian product.
Even a sparse set of bad \emph{pairs} can meet every large product.
A zero-error code may also change every function in the network.
A separation of closed regions must control all such codes, including those that give up a small fraction of the rate on each side.

Write $\Rzero$ and $\Rvan$ for the closed zero-error and vanishing-average-error rate regions, respectively, in bits per network use.
At length $n$ the two sources have independent uniform messages of sizes $N_L,N_R$ and rates $R_s=n^{-1}\log_2 N_s$.
Each sink demands only its own source message.
We state the bounds proved in the Lean~4 archive. Sections~\ref{sec:gap}, \ref{sec:matrix} and~\ref{sec:edge} sharpen the sum-rate bound, the error exponent and the coordination budget, respectively.

\begin{theorem}\label{thm:gap}
The directed acyclic network $G$ of Section~\ref{sec:graph} has $76$ vertices and $160$ edges.
For every integer $n\ge1$ it admits a length-$n$ code at $b=(168,168)$ with joint average error at most $2^{-n/27}$.
Every length-$n$ zero-error code on $G$ satisfies
\begin{equation}\label{eq:gap}
 \Delta=336n-\log_2(N_LN_R)\ \ge\ \frac{n}{26},
 \qquad R_L+R_R\le 336-\frac{1}{26}.
\end{equation}
Thus $b\in\Rvan(G)\setminus\Rzero(G)$.
If $G_\eta$ adds the edge $a_V\to a_A$ of capacity $\eta>0$, then $b\in\Rzero(G_\eta)$.
Nine bits on that edge suffice to send $168n$ bits per source without error in $n+1$ uses whenever $(n+1)\eta\ge9$.
\end{theorem}

\heading{Why two is minimal}
With one unicast pair, a cut of capacity $u$ distinguishes at most $2^{nu}$ successful inputs.
Thus $(1-p)N\le 2^{nu}$ at block error $p$, giving the min-cut upper bound as $p\to0$.
Conversely, decompose a maximum flow into paths and round down the number of bits sent on each path over $n$ uses.
The loss is bounded by the number of paths, so routing attains the min-cut in the zero-error closure~\cite{FF}.
Thus two pairs are necessary and sufficient.

\newpage
\subsection{Related work}\label{sec:related}

Langberg and Effros proved equality of the two capacities for colocated sources and for index coding~\cite[Theorems~1 and~2]{LE11}.
They related the general question to edge removal~\cite{LE11,LE20} and proved equality for undirected networks~\cite[Corollary~2]{Undirected}.
In Mergen's example~\cite[Sec.~I-A]{Mergen}, a prescribed adder creates a gap that disappears when the relay is free.
Here every relay is free, and the added edge lies in the two-unicast network itself.

\heading{From seven sinks to two}
In earlier work~\cite[Theorem~1 and Corollary~4]{PW}, we determined both closed regions for a network with four independent sources $C,X,Y,K$ and seven sinks.
One sink demanded $(C,X,Y)$, three demanded one component each, and three demanded $K$.
The vanishing-error box had corner $(24,12,12,24)$.
Zero error imposed exactly one further constraint, $2R_C+2R_X+2R_Y+3R_K\le167$.

We reuse the five internal words, the finite-field code and both ways of selecting translations from~\cite{PW}.
The seven recovery conditions require a new argument.
Two ports of one source may be arbitrarily dependent.
Each receiver can decode jointly from all its inputs.
At the corner, the two sink budgets force each port to be useful. Near the corner, we must quantify how much ambiguity a small rate deficit can hide.

\heading{Two-unicast reductions}
Kamath, Anantharam, Tse and Wang reduce exact zero-error feasibility for multiple unicasts to a two-unicast problem~\cite{KATW}.
For nonlinear codes, their preprint distinguishes exact feasibility from membership in the closed region~\cite[Theorem~6, Table~II and Remark~5]{KATW}.
Wong, Effros and Langberg~\cite{WEL} relate a capacity reduction to an edge-removal property.
Our converse directly bounds the rate loss at every block length.

A quantitative construction for index coding~\cite[Sec.~4, Theorem~5]{Two} feeds one common word to two output nodes with complementary inputs.
The test for attaining the cut bound is the same under both error conventions.
Its local estimate~\cite[Eq.~(10)]{Two} conditions on the entire opposite message.
The related construction in~\cite[Secs.~3.1 and~3.6]{Positive} treats general inner networks at the level of entropy outer bounds.
Our observations mix ports from both sources.
Lemma~\ref{lem:pair} conditions on just one opposite port.

\heading{Conditional resampling}
The inequality (I3) of Kaced and Romashchenko~\cite[Theorem~1]{KR} uses the exact hypotheses $I(A;B\mid C)=H(C\mid A,B)=0$.
Their resampling argument and line--parabola example underlie the four-source construction.
Their Theorem~5 shows that (I3) can fail for almost entropic points.
Here even $H(C\mid A,B)=o(n)$ under the original law would leave the ambiguity after resampling uncontrolled.
Lemma~\ref{lem:lift} supplies a uniform bound over all couplings of two source projections.

\subsection{Coding conventions}\label{sec:model}
All logarithms are binary.
In $n$ uses a capacity-$h$ edge carries one word with at most $2^{nh}$ possible values.
Each node may compute a different function of its inputs and local source data on each outgoing edge.
There is no other communication.
Message alphabets are finite and nonempty.
The block error $p$ is the probability that at least one sink errs.
All input-independent random tapes, including shared tapes, can be fixed jointly without increasing $p$.
At zero error the resulting code is correct on the whole message product.

Take the closure of nonnegative pairs $r$ for which codes of lengths tending to infinity have $\liminf R_s\ge r_s$ on each side.
For $\Rzero$ require $p=0$ in every block. For $\Rvan$ require $p\to0$, the $\varepsilon$-error convention used here.
The bound in~\eqref{eq:gap} persists under limits and downward restriction.

\newpage

\section{The two-unicast network}\label{sec:graph}

Source $s\in\{L,R\}$ holds $S_s$ and sink $t_s$ demands $S_s$.
Write $\bar L=R$, $\bar R=L$.
Each label $i$ in Table~\ref{tab:graph} denotes a word sent by its owner $s(i)$.
An observation $O_i$ lists parent words available to an encoder.
Each entry requires a separate edge.

\begin{table}[ht]
\centering
\begin{minipage}[t]{.532\linewidth}
\centering
\begin{tabular}[t]{@{}cccc@{}}
\toprule
$i$ & $s(i)$ & $h_i$ & $O_i$ \\
\midrule
$C$   & $L$ & 24 & $F_C,P_C$ \\
$X$   & $L$ & 12 & $F_X,P_X$ \\
$Y$   & $R$ & 12 & $F_Y,P_Y$ \\
$K$   & $R$ & 24 & $F_K,Q_B,Q_C$ \\
$P_C$ & $R$ & 24 & $F_C,W,X,Y,K$ \\
$P_X$ & $R$ & 12 & $F_X,W,C,Y,K$ \\
$P_Y$ & $L$ & 12 & $F_Y,W,C,X,K$ \\
$Q_B$ & $L$ & 24 & $F_K,Q_C,W,B,U$ \\
$Q_C$ & $L$ & 24 & $F_K,Q_B,W,C,V$ \\
\bottomrule
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{.455\linewidth}
\centering
\begin{tabular}[t]{@{}ccc@{}}
\toprule
$Z$ & Parents of $a_Z$ & Capacity \\
\midrule
$A$   & $C,X$ & 26 \\
$B$   & $C,Y$ & 24 \\
$U$   & $C,X,Y$ & 12 \\
$V$   & $X,Y$ & 21 \\
$W$   & $C,X,Y,K$ & 24 \\
$F_C$ & $A,B,P_C$ & 24 \\
$F_X$ & $A,B,P_X$ & 12 \\
$F_Y$ & $A,B,P_Y$ & 12 \\
$F_K$ & $W,A,U,Q_B,Q_C$ & 24 \\
\bottomrule
\end{tabular}
\end{minipage}

\medskip
\begin{tabular}{@{}ccc@{}}
\toprule
Word & Parents of its encoder & Head of the output edge \\
\midrule
$Z_i$ & $O_i,E_i$ & $b_{Z_i}$ \\
$I_i$ & $Z_i,E_i$ & $t_{s(i)}$ \\
$T_i$ & $Z_i,i$ & $t_{\overline{s(i)}}$ \\
\bottomrule
\end{tabular}
\caption{Port labels and observations (left), internal words (right) and the three final encoders repeated for each label (below). Each of the three final outputs has capacity $h_i$.}
\label{tab:graph}
\end{table}

\heading{Ports}
For each $i$ create distinct heads $v_i,v_{E_i}$.
Source $s(i)$ sends $i$ to $v_i$, and the opposite source sends a private port word $E_i$ to $v_{E_i}$.
Both edges have capacity $h_i$.
These are the only edges out of the sources.
Each source has one port from every pair and a total budget of $5\cdot24+4\cdot12=168$.

\heading{Encoders and fan-out}
For each $Z$ in the right table create $a_Z,b_Z$ and one edge $a_Z\to b_Z$ of the listed capacity.
For each $i$ create three more encoders $a_{Z_i},a_{I_i},a_{T_i}$ and a fresh relay $b_{Z_i}$, with output edges as in the lower table.
Expand each $O_i$.
For every occurrence of a parent $P$, add an edge of the capacity of $P$ from its head $v_P$ or $b_P$ to the indicated encoder.
There are no other edges.
Every such head has just one input.
It can compute different functions on different outgoing edges, but the full parent word determines all those functions' values.

\heading{Counts and cuts}
There are $4+18+18+9\cdot4=76$ vertices.
The internal table uses $27+9$ edges.
The final stages use $34+9$ edges into the $a_{Z_i}$, nine common edges, 36 edges into the other encoders and 18 edges into the sinks.
Including the 18 ports gives 160 edges.
The layers give a longest path of nine edges, for instance
\[
 L\to v_X\to a_A\to b_A\to a_{F_C}\to b_{F_C}\to a_{Z_C}\to b_{Z_C}\to a_{I_C}\to t_L.
\]
The tuple $\cT_s$ entering $t_s$ has budget 168 per use.
At joint error $p$, average over the opposite message first and fix a value for which at least a fraction $1-p$ of the messages on side $s$ succeed.
The successful inputs require distinct tuples, so $(1-p)N_s\le 2^{168n}$.
This bound holds also on $G_\eta$.

\newpage
\section{What the two receivers force}\label{sec:local}

The first two parts of Table~\ref{tab:graph} suggest an auxiliary problem with nine unicast pairs.
If the nine labels were independent messages and each $O_i$ fed a separate receiver demanding $i$, one could vary an auxiliary message while holding the others fixed.
Here those labels are functions of just two messages.
The last stage of each row lets one common word $Z_i$ serve two different receivers.
For example, if $O_i$ supplies an estimate $\widehat i$, an encoder and the two nodes downstream can use bitwise addition to send
\begin{equation}\label{eq:xor}
 Z_i=\widehat i\oplus E_i,\qquad I_i=Z_i\oplus E_i,\qquad T_i=Z_i\oplus i.
\end{equation}
A correct estimate delivers $(i,E_i)$.
We now let all the functions in Figure~\ref{fig:pair} vary.
In particular $T_i$ may carry information about the opposite message beyond $E_i$.
We show that uncertainty about $i$ given $O_i,E_i$ forces a loss in the sum rate.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
  enc/.style={draw=black,fill=white,rounded corners=2pt,minimum width=1.35cm,
    minimum height=.66cm,inner sep=3pt},
  head/.style={draw=black,fill=white,minimum width=1.15cm,minimum height=.60cm,inner sep=2pt},
  flow/.style={->,draw=black,line width=.62pt},
  side/.style={->,draw=black,densely dashed,line width=.62pt}]
\node[enc] (z) at (2.05,0) {$a_{Z_i}$};
\node[head] (b) at (4.9,0) {$b_{Z_i}$};
\node[enc] (u) at (7.70,.75) {$a_{I_i}$};
\node[enc] (v) at (7.70,-.75) {$a_{T_i}$};
\node (o) at (0,0) {$O_i$};
\node (e) at (2.05,1.55) {$v_{E_i}$};
\node (i) at (2.05,-1.55) {$v_i$};
\node (l) at (10.25,.75) {$t_{s(i)}$};
\node (r) at (10.25,-.75) {$t_{\overline{s(i)}}$};
\draw[flow,double distance=1.1pt] (o) -- (z);
\draw[flow] (z) -- node[above] {$Z_i$} (b);
\draw[flow] (b.east) -- (u.west);
\draw[flow] (b.east) -- (v.west);
\draw[flow] (u) -- node[above] {$I_i$} (l);
\draw[flow] (v) -- node[above] {$T_i$} (r);
\draw[side] (e) -- (z);
\draw[side] (e.east) -| (u.north);
\draw[side] (i.east) -| (v.south);
\end{tikzpicture}
\caption{One of the nine rows. Dashed arrows show the side inputs. The double arrow stands for the separate edges from the heads in $O_i$. The two outgoing edges of $b_{Z_i}$ may carry different functions of $Z_i$.}
\label{fig:pair}
\end{figure}

\subsection{Two budget estimates}\label{sec:budgets}

Fix a zero-error code and use the independent uniform input law.
Put $c_i=nh_i$, $\Delta_s=168n-H(S_s)$ and $\Delta=\Delta_L+\Delta_R$.
Use $c(D)$ for the sum of bit budgets in a tuple $D$.
The port tuple of each source determines its message.
Indeed, if two distinct messages gave the same tuple, fixing the other message would give identical observations at the intended sink.
Thus the total entropy of the 18 ports is $336n-\Delta$.

Let $D$ be any subset of the ports and $D^c$ its complement among all ports.
Subtracting the budgets of the complementary ports gives
\[
 H(D\mid D^c)\ge c(D)-\Delta .
\]
If all of $D$ belongs to side $s$, independence of the sources lets us replace $\Delta$ by $\Delta_s$.
In particular $I(D;D^c)\le\Delta_s$ in this case.

For any subtuple $B_0$ of the actual wires $\cT_s$ of bit budget $v$, we have
\begin{equation}\label{eq:cut}
 I(B_0;S_s)\ge v-\Delta_s .
\end{equation}
Indeed the full tuple determines $S_s$ and the other wires contribute at most $168n-v$ additional bits.
This argument works under \emph{any} joint law preserving the marginal of $S_s$, since decoding is correct on every pair.
Under the original product law, independence also gives $I(B_0;S_s\mid P)\ge v-\Delta_s$ for any function $P$ of the opposite message.
After changing the law in Section~\ref{sec:cross}, we will use only~\eqref{eq:cut}.

\newpage
\subsection{The common word}\label{sec:pair}

\begin{lemma}\label{lem:pair}
For each label in Table~\ref{tab:graph},
\begin{equation}\label{eq:pair}
 H(i\mid O_i,E_i)\le\Delta,\qquad
 H(i\mid O_i)\le\Delta+\Delta_{\overline{s(i)}} .
\end{equation}
\end{lemma}

\begin{proof}
Set $s=s(i)$, $t=\bar s$, $E=E_i$, $Z=Z_i$ and $c=c_i$.
The word $I_i$ is a function of $Z,E$, and $E$ is independent of $S_s$.
Consequently~\eqref{eq:cut} gives
\[
 c-\Delta_s\le I(I_i;S_s)\le I(Z;S_s\mid E).
\]
Since $E$ is a function of $S_t$, split $I(T_i;S_t)$ as $I(T_i;E)+I(T_i;S_t\mid E)$.
The first term is at most $I(Z,i;E)$.
For the second term, conditional independence of $S_s,S_t$ given $E$ and the fact that $S_s$ determines $i$ give
\[
 \begin{aligned}
 I(T_i;S_t\mid E)
 &\le I(T_i,S_s;S_t\mid E)=I(T_i;S_t\mid E,S_s)\\
 &\le H(T_i\mid E,S_s)\le H(Z\mid E,S_s).
 \end{aligned}
\]
Adding the two receiver requirements now accounts for the common edge just once.
\begin{equation}\label{eq:two}
\begin{aligned}
 2c-\Delta
 &\le I(I_i;S_s)+I(T_i;S_t)\\
 &\le I(Z;S_s\mid E)+H(Z\mid E,S_s)+I(Z,i;E)\\
 &= H(Z\mid E)+I(Z,i;E)\\
 &= H(Z\mid i)+I(Z;i\mid E)\\
 &\le c+I(O_i;i\mid E).
\end{aligned}
\end{equation}
The last equality uses $I(i;E)=0$.
The last inequality uses the capacity of $Z$ and the fact that $O_i,E$ determine $Z$.
Hence $I(O_i;i\mid E)\ge c-\Delta$, proving the first claim since $H(i\mid E)\le c$.
For the second, both $i$ and $O_i$ are functions of the ports other than $E$.
The additional cost $I(i;E\mid O_i)$ is therefore at most $\Delta_t$ by the port estimate.
\end{proof}

\subsection{Five auxiliary ports and a shared encoder}\label{sec:secondary}

Let $M=(C,X,Y)$ and call $C,X,Y,K$ the core ports.
The auxiliary ports fall into four groups according to their common encoder,
\[
 \cP_C=\{P_C\},\quad \cP_X=\{P_X\},\quad
 \cP_Y=\{P_Y\},\quad \cP_K=\{Q_B,Q_C\}.
\]
For $p\in\cP_i$, its row contains $F_i$, the other members of $\cP_i$ and a tuple $B_p$ determined by $M,K$ as shown below.
\[
\begin{array}{c|ccc|cc}
p & P_C & P_X & P_Y & Q_B & Q_C\\
\hline
 B_p & (W,X,Y,K)&(W,C,Y,K)&(W,C,X,K)&(W,B,U)&(W,C,V)
\end{array}
\]
The aim is to recover $i$ approximately in entropy from $B_p$ alone.
For example, $O_{Q_B}$ contains $F_K,Q_C$ in addition to $W,B,U$.
The shared word $F_K$ has to help recover both $Q_B$ and $K$.
We account for its entropy once.

Let $S$ denote the possibly empty tuple of other members of $\cP_i$, and put $D=(S,E_i,E_p)$.
Up to order, $O_i=(F_i,S,p)$ and $O_p=(F_i,S,B_p)$.
Adding $F_i$ to the variables whose entropy we bound, and applying~\eqref{eq:pair} first to $p$ and then to $i$, gives
\[
\begin{aligned}
 H(i,p,D\mid B_p)
 &\le H(D)+H(F_i)+H(p\mid F_i,D,B_p)+H(i\mid F_i,D,p)\\
 &\le c(D)+c_i+2\Delta .
\end{aligned}
\]
\newpage
The ports in $(p,D)$ are distinct and disjoint from $(M,K)$.
Since $c_p=c_i$ and $i,B_p$ are functions of the core ports,
\[
 H(p,D\mid i,B_p)\ge H(p,D\mid M,K)\ge c_i+c(D)-\Delta .
\]
Subtracting from the preceding upper bound proves all five estimates
\begin{equation}\label{eq:res}
 H(i\mid B_p)\le 3\Delta\qquad (p\in\cP_i).
\end{equation}
In particular the same $F_K$ works in the argument for $Q_B$ and for $Q_C$.
In each application the other auxiliary is in $D$.

The sixth observation, $(W,A,U)$, sits at the input of the encoder for $F_K$.
If we supply $Q_B,Q_C,E_K$ as well, we can form $F_K$ and use the row for $K$.
Accounting for these ports by conditional mutual information gives
\begin{equation}\label{eq:au}
\begin{aligned}
 H(K\mid W,A,U)
 &\le H(K\mid F_K,Q_B,Q_C,E_K)\\
 &\quad + I(K;Q_B,Q_C,E_K\mid W,A,U)\\
 &\le \Delta+I(M,K;Q_B,Q_C,E_K)\le 2\Delta.
\end{aligned}
\end{equation}
Here $(W,A,U)$ is determined by $M,K$, so the last step follows from the port budgets.

\section{Changing the pairing of the observations}\label{sec:cross}

The primary observation consists of $A=A(C,X)$ and $B=B(C,Y)$.
At fixed $C,W,K$ we will form a new pair by drawing the two inputs $X$ and $Y$ independently from their respective conditional laws.
The resulting pair can come from a triple whose transmitted word differs from the old $W$.

\heading{A three-row example}
Take independent uniform port images $\{00,01,10\}$ for $(C,X)$ and $\{00,10,11\}$ for $(Y,K)$.
Set $A=X$ and $B=Y$.
At $K=0$ let $W=0$ precisely on the three triples in the left table.
The right table gives the probability of $(A',B')=(0,1)$ contributed by each value of $C$ after the independent draws, conditional on $K=W=0$.
\[
\begin{array}{ccc|cc}
 C&X&Y&A&B\\ \hline
 0&0&0&0&0\\
 0&1&1&1&1\\
 1&0&1&0&1
\end{array}
\qquad\longrightarrow\qquad
\begin{array}{c|c}
 c & \Pr(C=c,A'=0,B'=1\mid W=K=0)\\ \hline
 0 & (2/3)(1/2)(1/2)=1/6\\
 1 & (1/3)(1)(1)=1/3
\end{array}
\]
Initially $(A,B)$ identifies the row within this fiber.
After resampling, $(0,1)$ is ambiguous.
The new triple $(0,0,1)$ lies outside the fiber.
This example concerns the inference within a single fiber.
In particular, applying an entropy estimate separately on each fiber would require the wrong marginals.
Instead we first average the resampled law over the old conditioning variables.

\subsection{Lifting couplings to the source messages}

Write $m=(C,X)$ and $y=Y$.
The two marginals of interest are the original laws of $m$ and $y$.
A coupling $\nu$ is any joint law with these two marginals.
The source messages may have many completions of the same $m$ or the same $y$.
We choose their conditional laws so that each source still has its original entropy, making the sink bound~\eqref{eq:cut} available under the new pairing.

\newpage
\begin{lemma}\label{lem:lift}
For every such coupling, evaluating $A,B$ on the coupled inputs gives
\begin{equation}\label{eq:lift}
 H_\nu(m\mid A,B)\le\Delta,\qquad H_\nu(y\mid A,B)\le\Delta .
\end{equation}
\end{lemma}

\begin{proof}
Given $(m,y)$ drawn from $\nu$, draw the full messages independently from their original conditional laws. The lifted distribution has mass
\[
 \nu(m,y)\,\Pr(S_L=s_L\mid m)\,\Pr(S_R=s_R\mid y)
\]
on $(m,y,s_L,s_R)$, with the kernels needed only on the original marginal supports.
Each full source marginal is unchanged.
Every resulting message pair is legal, so both decoders still succeed.

The two wires $I_*=(I_C,I_X)$, of total budget $36n$, are determined by
\[
 (A,B,q),\qquad q=(P_C,E_C,P_X,E_X).
\]
Indeed $F_C,F_X$ depend only on $A,B$ and their respective masks.
The subsequent encoders use these words, the same masks and $E_C,E_X$.
All four entries of $q$ belong to the right source.
Given $m$, the remaining choice of $S_L$ is independent of $(y,S_R)$ in the lift.
Thus~\eqref{eq:cut} implies
\[
 I_\nu(I_*;m)=I_\nu(I_*;S_L)\ge36n-\Delta_L,\qquad
 H_\nu(m\mid I_*)\le\Delta_L .
\]
The pair $(y,q)$ retains its law, and $q$ and $m$ are independent given $y$.
Since $I_*$ is determined by $(A,B,q)$ and $(A,B)$ by $(m,y)$,
\[
\begin{aligned}
 H_\nu(m\mid A,B)
 &\le H_\nu(m\mid I_*)+I_\nu(m;q\mid A,B)\\
 &\le\Delta_L+I_\nu(m,y;q)
 =\Delta_L+I(y;q)\le\Delta_L+\Delta_R.
\end{aligned}
\]
The final bound uses the original right port budget.
For the other direction $I_Y$ has budget $12n$ and is determined by $A,B,q'$ with $q'=(P_Y,E_Y)$ on the left.
Now $I_\nu(I_Y;y)=I_\nu(I_Y;S_R)$ and $I_\nu(m,y;q')=I(m;q')\le\Delta_L$.
This gives $H_\nu(y\mid A,B)\le\Delta_R+\Delta_L$.
\end{proof}

\subsection{Keeping the old conditioning variables}\label{sec:resample}

Draw $C,W,K$ under the original law.
Conditional on these three variables draw $X',Y'$ independently with laws $\Pr(X\in\cdot\mid C,W,K)$ and $\Pr(Y\in\cdot\mid C,W,K)$.
Set $A'=A(C,X')$ and $B'=B(C,Y')$.
After averaging over $C,W,K$, the pair $((C,X'),Y')$ has the required two marginals.
Write $T=(W,K)$, retaining the \emph{old} values.
We need the ambiguity of the entire triple, since recovering $C$ alone would leave two more recovery costs.
Conditioning reduces entropy, so Lemma~\ref{lem:lift} applied to the averaged coupling gives
\begin{equation}\label{eq:joint}
\begin{aligned}
 H(C,X',Y'\mid A',B',T)
 &\le H(C,X'\mid A',B')+H(Y'\mid A',B')\\
 &\le 2\Delta .
\end{aligned}
\end{equation}
The lift need not reproduce $T$. In particular we do not require $W(C,X',Y',K)=W$.

\heading{Why the original law is insufficient}
Take independent uniform $\alpha,\beta,X,Y$ in $\mathbb F_q$, $q=2^{12n}$, with $K$ independent. Put $C=(\alpha,\beta)$, $A=(X,\alpha X+\beta)$, $B=(Y,\alpha Y+\beta)$ and $W=\{X,Y\}$.
Then $H(C\mid A,B)=12n/q$, since the slope is undetermined exactly when $X=Y$.
Resampling gives a match with probability one on a repeated pair and $1/2$ otherwise, hence $(1+1/q)/2$ overall. Even given the old unordered pair, a single point leaves the slope uniform.
Thus $H(C\mid A',B',T)=6n(1+1/q)$.
This example uses only the local maps, without sink constraints.

\newpage
\section{The zero-error sum-rate bound}\label{sec:gap}

Keep $T=(W,K)$ and write $h=H(M,K)$, where $M=(C,X,Y)$.
We will bound three copies of $h$ by grouping each observation with $T$.
This keeps the same key in all three terms and avoids separate lower bounds on its conditional entropy.

\heading{The crossed observation}
The two draws are independent given $C,T$, and each has its original conditional law. Hence
\[
\begin{aligned}
 H(C,X,T)+H(C,Y,T)-H(C,T)
 &=H(C,X',Y',T)\\
 &\le H(A',B',T)+2\Delta\\
 &\le H(A,T)+H(B,T)-H(T)+2\Delta .
\end{aligned}
\]
The first inequality uses~\eqref{eq:joint}. The last uses subadditivity given $T$ and the unchanged marginals of $(A',T)$ and $(B',T)$.
Rearranging gives
\begin{equation}\label{eq:cross}
\begin{aligned}
 &H(C,X,T)+H(C,Y,T)+H(T)\\
 &\qquad\le H(A,T)+H(B,T)+H(C,T)+2\Delta .
\end{aligned}
\end{equation}

\heading{Three copies of the core}
For $i=C,X,Y$ let $M_{-i}$ denote the other two components of $M$. Put
\[
 d_i=H(i\mid M_{-i},T),\qquad
 k_{PZ}=H(K\mid W,P,Z),\qquad
 \keypairs=\{(A,U),(B,U),(C,V)\}.
\]
As $W$ is a function of $M,K$, the first two terms on the left of~\eqref{eq:cross} are $h-d_Y$ and $h-d_X$.
The third satisfies $H(T)\ge h-d_C-H(X,Y)\ge h-d_C-24n$.
For each $(P,Z)\in\keypairs$ we have
\[
 H(P,T)\le H(W,P,Z,K)\le H(W)+H(P)+H(Z)+k_{PZ}.
\]
The three budgets on the right of~\eqref{eq:cross} therefore total at most
$(3\cdot24+26+24+24+2\cdot12+21)n=191n$ before the key losses.
It follows that
\begin{equation}\label{eq:cost}
 3h\le 215n+2\Delta+\sum_{i\in\{C,X,Y\}}d_i+\sum_{(P,Z)\in\keypairs} k_{PZ}.
\end{equation}
By~\eqref{eq:res} and~\eqref{eq:au}, the two sums together cost at most $(5\cdot3+2)\Delta$.
Since $h\ge72n-\Delta$, we obtain $n\le22\Delta$, which implies $n\le26\Delta$ as required in~\eqref{eq:gap}.

\heading{Charging disjoint ports}
The preceding calculation lets every group of auxiliary ports spend the entire deficit.
To see how much they can spend together, let $r=72n-h$ and for $i=C,X,Y,K$ put
\[
 D_i=(\cP_i,E_i,(E_p)_{p\in\cP_i}),\qquad
 e_i=c(D_i)-H(D_i\mid M,K).
\]
Here $\cP_i$ in a tuple means the list of its port words.
The four groups partition the fourteen noncore ports.
Their joint conditional entropy is $336n-\Delta-h$, and their total budget is $264n$.
Conditional subadditivity gives
\[
 e_i\ge0,\qquad \sum_i e_i\le\Delta-r.
\]

For any subtuple $J$ of $D_i$, we have $H(J\mid M,K)\ge c(J)-e_i$ by subtracting the budget of its complement in $D_i$.
In the proof of~\eqref{eq:res}, the tuple $(p,D)$ is such a subtuple.
Only the lower bound on its conditional entropy changes.
Thus
\[
 d_i\le 2\Delta+e_i\quad(i=C,X,Y),\qquad
 k_{BU},k_{CV}\le 2\Delta+e_K .
\]
In~\eqref{eq:au}, $J=(Q_B,Q_C,E_K)$ lies in $D_K$, so $I(M,K;J)\le e_K$ and $k_{AU}\le\Delta+e_K$.
Using these estimates in~\eqref{eq:cost} gives
\[
\begin{aligned}
 216n-3r=3h
 &\le 215n+13\Delta+e_C+e_X+e_Y+3e_K\\
 &\le 215n+16\Delta-3r .
\end{aligned}
\]
Consequently every zero-error code on this graph satisfies
\begin{equation}\label{eq:strong}
 n\le16\Delta,\qquad R_L+R_R\le336-\frac{1}{16}.
\end{equation}
Appendices~\ref{app:three} and~\ref{app:list} give a counting interpretation and a separate, weaker bound.

\section{A code at the corner}\label{sec:code}

Take two independent uniform bit strings of length $168n$.
Split each into its nine ports at their full lengths.
In this code the 18 ports are independent, and every one-input relay forwards its word unchanged on every outgoing edge.
We describe how the two sinks recover their slots in the original order.

\subsection{Two points on a line}

Work over $\F=\F_2[t]/(t^3+t+1)$.
The cubic has no binary root and is irreducible.
One element occupies three bits.
Write $C=(\alpha,\beta)$ and $K=(K_1,K_2)$, so that $\alpha,\beta,X,Y,K_1,K_2$ are six vectors of $4n$ field elements.
All field operations on vectors are coordinatewise.
Put
\[
 d=\alpha-X-Y,\qquad e=\beta+XY,\qquad D=(d,e).
\]
The identity
\[
 z^2+dz+e=\alpha z+\beta+(z-X)(z-Y)
\]
puts the two points with abscissae $X,Y$ on both the line and the monic quadratic.
In each coordinate, two points with distinct abscissae determine the line.
Even one point on the quadratic determines $e$ when $d$ is known.
These two ways of reading the points serve different receivers.

Fix a binary linear map $L_n$ from $12n$ bits to $2n$ bits, to be chosen below.
Use the five internal words
\begin{equation}\label{eq:field}
\begin{aligned}
 A&=(X,\alpha X+\beta,L_n\alpha), & B&=(Y,\alpha Y+\beta),\\
 U&=d, & W&=K+D,\\
 V&=(\{X_j,Y_j\})_{j=1}^{4n}. &&
\end{aligned}
\end{equation}
The braces denote unordered pairs with repetitions.
There are 36 possible pairs, and $36^4=1\,679\,616<2^{21}$, so four successive pairs fit into 21 bits.
Thus $V$ fits in $21n$ bits.
The lengths of $A,B,U,W$ are $26n,24n,12n,24n$ bits, respectively.

\heading{Primary recovery}
Read $X,Y$ and both line values from $A,B$.
Where $X_j\ne Y_j$, divide the difference of the line values by $X_j-Y_j$ to recover $\alpha_j$.
For the remaining positions $\cD=\{j:X_j=Y_j\}$, subtract the known contribution from $L_n\alpha$.
If $L_n$ is injective on the binary subspace supported on the field coordinates in $\cD$, this determines all missing slopes.
One line value then gives $\beta$.
Fix a deterministic choice of solution in case of ambiguity.

\heading{Secondary recovery}
The pair $W,K$ gives $D$.
With $X,Y$ this recovers $C=(d+X+Y,e-XY)$.
With $C$ and either abscissa it recovers the other from $d$.
For the key, either point $(z,v)$ together with $U=d$ gives $e=v-z^2-dz$.
Also $C,V$ determines $D$ by symmetry of the sum and product.
Thus each of $(W,A,U)$, $(W,B,U)$ and $(W,C,V)$ recovers $K$ exactly.

\subsection{From seven observations to eighteen deliveries}\label{sec:deliveries}

For $i=C,X,Y$ compute $\widetilde i$ from $A,B$ by primary recovery.
Compute $\widetilde K$ from $W,A,U$.
The four encoders of the $F_i$ in Table~\ref{tab:graph} send
\begin{equation}\label{eq:masks}
 F_i=\widetilde i\ \oplus\!\bigoplus_{p\in\cP_i}p,\qquad i\in\{C,X,Y,K\}.
\end{equation}
All summands have $c_i$ bits.
At $a_{Z_i}$ for a core label, $O_i$ supplies all the masks and hence the estimate $\widetilde i$.
For $p\in\cP_i$, the encoder $a_{Z_p}$ receives $F_i$, all the other masks in $\cP_i$ and $B_p$.
It computes the true $i$ by secondary recovery and cancels it and the other masks from $F_i$.
This gives $p$ whenever $\widetilde i=i$.
For example $O_{Q_B}$ gives $F_K,Q_C,W,B,U$, so this cancellation is $F_K\oplus Q_C\oplus K$.

Using the resulting nine estimates in~\eqref{eq:xor} delivers the correct 18 slots simultaneously whenever the slope recovery succeeds.
Each sink concatenates its nine slots.
There is only one failure event to bound.

\heading{Two zero-error points}
The same delivery rule works with the binary codes in~\cite[Sec.~5]{PW}.
They meet all seven recovery requirements with one bit missing from $C$ at length two or from $K$ at length three.
Pad the shortened word with a zero at its port, drop the padding when applying the binary code and restore it before masking or cancellation.
With all other ports full, the left and right message lengths are $(335,336)$ bits in two uses and $(504,503)$ bits in three.
Repetition gives the rate pairs $(168-1/2,168)$ and $(168,168-1/3)$ in $\Rzero(G)$.
Together with~\eqref{eq:strong}, this places the loss in zero-error sum capacity between $1/16$ and $1/3$.

\subsection{Choosing the binary map}\label{sec:matrix}

Take a $2n$ by $12n$ matrix of independent fair bits.
Each row maps a given nonzero vector to zero with probability $1/2$, so the chance that the matrix annihilates it is $2^{-2n}$.
Conditional on a fixed set of $j$ erased field positions, at most $2^{3j}-1$ nonzero vectors need to be excluded.
By the union bound, the probability of noninjectivity on the indicated subspace is at most
\[
 \min(1,2^{3j-2n})\le (3/2)^{j-2n/3}.
\]
For $j-2n/3<0$ use $8>3/2$, and otherwise bound the left side by one.
Under the full corner law the erasure count is binomial with $4n$ trials and probability $1/8$.
Averaging over the input and matrix gives an upper bound
\[
 \left(\frac78+\frac18\cdot\frac32\right)^{4n}\left(\frac23\right)^{2n/3}
 =\rho^{n/3},\qquad
 \rho=\left(\frac{17}{16}\right)^{12}\frac49 .
\]
Since $2\cdot17^{108}4^9<16^{108}9^9$, we have $\rho^9<1/2$.
More generally, using $u$ in place of $3/2$ gives a bound of $[(7/8+u/8)^4u^{-2/3}]^n$ for $1\le u\le8$.
The logarithmic derivative of the bracket is $4/(7+u)-2/(3u)$, so its minimum occurs at $u=7/5$.
The minimum is $(21/20)^4(5/7)^{2/3}<2^{-1/24}$.
For each $n$ fix a matrix whose probability of noninjectivity is at most $2^{-n/24}$ and hence at most $2^{-n/27}$.
It is part of the code before the messages are chosen.
This proves the vanishing-error assertion of Theorem~\ref{thm:gap}.

\newpage
\section{Discontinuity under removal of a single edge}\label{sec:edge}

In $G$ there is no directed path from $v_Y$ to $a_A$ or from $v_X$ to $a_B$.
The encoders $a_V,a_U,a_W$ receive both inputs but have no path to either point encoder.
For the forwarding program of Section~\ref{sec:code}, no shift chosen from the left message alone guarantees injectivity on the erased coordinates.
The right source can have $Y$ equal to the shifted $X$, erasing all $12n$ slope bits while the syndrome has only $2n$ bits.
Section~\ref{sec:gap} excludes zero-error rates approaching $b$ even if all encoders are changed.

Add the single edge $a_V\to a_A$.
The network remains acyclic, with 161 edges and longest path length ten.
An index on that edge can depend on both $X$ and $Y$.
We show that nine bits always suffice for a suitable table known throughout the network.

\heading{Covering by translations}
For the fixed $L_n$ of Section~\ref{sec:matrix}, call $z\in\F^{4n}$ bad if the matrix fails to be injective on the subspace supported on the zero coordinates of $z$.
Because $X-Y$ is uniform, the bad fraction is at most $2^{-n/27}$.
Select 512 independent uniform translations.
For any fixed $z$, the 512 translated values are independent and uniform.
The expected number of vectors for which all 512 translations are bad is at most
\[
 2^{12n}(2^{-n/27})^{512}=2^{-188n/27}<1 .
\]
Fix a list $t_0,\ldots,t_{511}$ that misses none.
Use a fixed rule to choose a good index $j$ for each difference, for example the least one with $X-Y+t_j$ good. Put $X^\star=X+t_j$.

\heading{A limit of the translation method}
For $n\ge8$, even five choices cannot guarantee injectivity, allowing a different $2n$-row matrix with each shift.
Assign each choice a disjoint set of $\lfloor 2n/3\rfloor+1$ coordinates. This fits since $5(2n/3+1)\le4n$.
On its assigned set put $z$ equal to the negative of that shift.
Each choice then erases more than $2n$ slope bits, so every corresponding restriction has a nonzero kernel.
This obstruction concerns only the stated injectivity test.

\heading{Who computes and who receives the index}
Use the original length-$n$ messages in $n+1$ uses.
All ports carry their true data.
The three encoders $a_V,a_U,a_W$ compute $j$ from the same $X,Y$ and the same ordered list.
Only $a_V$ sends it to $a_A$ on the new edge.
Use~\eqref{eq:field} with $X^\star$ in place of $X$.
The word $B$ is unchanged.
Append $j$ to $A,W$ and forward it on every outgoing copy of these two words.
The bit count below applies separately to each edge.
\[
\begin{array}{c|c|c|c}
 \text{Word}&\text{Copies after the head}&\text{Bits on each edge}&\text{Available bits}\\ \hline
 A&4&26n+9&26(n+1)\\
 W&6&24n+9&24(n+1)
\end{array}
\]
No other old edge needs extra bits.
Figure~\ref{fig:index} traces the index to the encoders that use it.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small,
 v/.style={draw=black,fill=white,minimum height=.70cm,minimum width=1.25cm,rounded corners=2pt},
 use/.style={draw=black,minimum height=.70cm,minimum width=3.1cm,rounded corners=2pt},
 copy/.style={->,line width=.68pt,draw=black}]
\node[v] (V) at (0,0) {$a_V$};
\node[v] (A) at (3.25,0) {$a_A$};
\node[v] (W) at (3.25,-1.38) {$a_W$};
\node[v] (BA) at (5.85,0) {$b_A$};
\node[v] (BW) at (5.85,-1.38) {$b_W$};
\node[use] (FA) at (9.5,0) {$a_{F_C},a_{F_X},a_{F_Y}$};
\node[use] (ZW) at (9.5,-1.38) {$a_{Z_{P_C}},a_{Z_{P_X}},a_{Z_{P_Y}}$};
\draw[->,black,line width=1.1pt] (V) -- node[above] {new edge} node[below] {$j$} (A);
\draw[copy] (A) -- node[above] {$A,j$} (BA);
\draw[copy] (W) -- node[above] {$W,j$} (BW);
\draw[copy] (BA) -- (FA);
\draw[copy] (BW) -- (ZW);
\node[align=center,font=\footnotesize,text=black] at (0,-1.38) {$a_W$ computes $j$\\from $X,Y$};
\end{tikzpicture}
\caption{Routes to the encoders that read the index. Each arrow into a group represents three edges. The remaining copies of $A,W$ also carry $j$, which their recipients can ignore.}
\label{fig:index}
\end{figure}

\newpage
\heading{Recovering the original messages}
The encoders of $F_C,F_X,F_Y$ read $j$ from $A$ and recover $C,X^\star,Y$ exactly.
They undo the translation before~\eqref{eq:masks}, so the mask for $X$ uses the true $X$.
The encoder of $F_K$ uses the consistent translated data and ignores $j$.

The encoders of $Z_{P_C}$ and $Z_{P_Y}$ read $j$ from $W$ and translate their raw $X$ before secondary recovery.
The encoder of $Z_{P_X}$ obtains $X^\star$ from $W,K,C,Y$ and subtracts $t_j$.
Both secondary key recoveries use the translated data without needing the index.
All nine estimates therefore equal the original labels, and~\eqref{eq:xor} supplies both messages exactly.

For fixed $\eta>0$, the new edge can transmit the index once $(n+1)\eta\ge9$.
The two rates are then $168n/(n+1)$ and tend to 168.
At $\eta=0$ the edge has a singleton alphabet, so it can be deleted.
The cut bound of Section~\ref{sec:graph} and~\eqref{eq:strong} give a jump of at least $1/16$ in the supremum of the zero-error sum rate.
This completes the proof of Theorem~\ref{thm:gap}.

\heading{Five bits if the index also selects the matrix}
The matrix selection argument of~\cite[Sec.~6]{PW} works on this graph because $a_A$ writes the syndrome and every encoder that reads it receives the index in $A$.
For each $a\in\F$ take the constant shift $(a,\ldots,a)$ and three independent random matrices as in Section~\ref{sec:matrix}, with all 24 matrices independent.
For a fixed difference $z$ the eight sets $E_a=\{j:z_j+a=0\}$ partition the $4n$ positions.
For each matrix at $a$ the probability of failure is at most $(2^{3|E_a|}-1)2^{-2n}$.
The probability that all choices fail is strictly less than
\[
 \prod_{a\in\F}2^{3(3|E_a|-2n)}=2^{-12n}.
\]
The strict inequality matters because there are $2^{12n}$ differences.
A union bound gives a fixed family that works for all of them.
The three encoders seeing $X,Y$ select the first successful shift and matrix in a fixed order by testing injectivity on the corresponding subspace.
They need no slope data.
The five-bit index follows the same routes as before, so $(n+1)\eta\ge5$ now suffices.
The exact zero-error region of $G$ and the minimum coordination budget on this edge remain undetermined.

\appendix
\section{A three-source comparison}\label{app:three}

This comparison isolates one difficulty caused by merging sources.
Let a single source $J$ produce $C,X$ on two edges of capacities 24 and 12, with separate one-input heads.
Keep $Y,K$ as independent sources, also independent of $J$.
Take the first five rows of the internal-word table in Table~\ref{tab:graph}, and use the seven receivers below in place of the rest of the network.
Each entry in a parent or receiver tuple specifies a separate edge from the corresponding head or source.
The capacity of \emph{each} edge out of $Y$ is 12, and out of $K$ it is 24.
Copies from a one-input head have the capacity of its incoming edge.
All outgoing functions may differ.
Revealing the full indicated words only helps a decoder.
\[
 \begin{array}{c|c@{\qquad\qquad}c|c}
 \text{Observation}&\text{Demand}&\text{Observation}&\text{Demand}\\ \hline
 A,B&J,Y & W,A,U&K\\
 W,C,Y,K&J & W,B,U&K\\
 W,C,X,K&Y & W,C,V&K\\
 W,X,Y,K&J &&
 \end{array}
\]

For a zero-error code, fixing $Y$ in the first receiver shows that $J\mapsto(C,X)$ is injective.
Let $\Omega$ be its image and $\mathcal X_c=\{x:(c,x)\in\Omega\}$.
Even when $\Omega$ is not a product, every $x\in\mathcal X_c$ can be paired with every $y$ in the alphabet $\mathcal Y$ of $Y$.
At fixed $c$, the maps $x\mapsto A(c,x)$ and $y\mapsto B(c,y)$ are therefore injective on the appropriate sets.
The rectangles $A(c,\mathcal X_c)\times B(c,\mathcal Y)$ are disjoint for distinct $c$, since their intersections would give the first receiver two possible values of $J$.

\heading{Counting a fiber}
Fix $k,w$ and let $m_{kw}$ count triples $(c,x,y)$ with $W(c,x,y,k)=w$.
Write $a_{kw},b_{kw},g_{kw}$ for the projection sizes onto $A,B,C$ and $t_c$ for the number of triples at $c$.
Use $N_P$ for the number of values taken by word or message $P$.
At each $c$ the receivers given $(W,C,Y,K)$ and $(W,C,X,K)$ make the slice a matching between $x$ and $y$.
Crossing its endpoints gives $t_c^2$ distinct pairs in the $A,B$ projections.
Those pairs belong to disjoint rectangles for different $c$, even if the crossed triples change $W$.
Cauchy--Schwarz and the receiver given $(W,X,Y,K)$ yield, respectively,
\[
 m_{kw}^2\le g_{kw}\sum_c t_c^2\le g_{kw}a_{kw}b_{kw},
 \qquad m_{kw}\le N_XN_Y .
\]
At fixed $w$, the three receivers demanding $K$ give
\[
 \sum_k a_{kw}\le N_A N_U,\qquad
 \sum_k b_{kw}\le N_B N_U,\qquad
 \sum_k g_{kw}\le N_C N_V .
\]
For example, the images on $(A,U)$ for different $k$ are disjoint and each has at least $a_{kw}$ elements.
Take cube roots in $m_{kw}^3\le N_XN_Y a_{kw}b_{kw}g_{kw}$ and apply H\"older's inequality over $k$.
Summation over $w$ gives
\[
 N_JN_YN_K=\sum_{w,k}m_{kw}
 \le N_W\big[N_XN_Y(N_A N_U)(N_B N_U)(N_C N_V)\big]^{1/3}.
\]
Cubing and canceling one $N_Y$ yields
\[
 N_J^3 N_Y^2 N_K^3\le N_C N_X N_A N_B N_U^2 N_V N_W^3,
 \qquad 3R_J+2R_Y+3R_K\le203 .
\]
The capacity sum is $24+12+26+24+24+21+72=203$, whereas $(36,12,24)$ gives 204.
The code of Section~\ref{sec:code} with $J=(C,X)$ achieves this corner with vanishing error.
Each receiver that recovers a component of $J$ by secondary recovery also has the other component.
For the repair of Section~\ref{sec:edge}, the primary receiver reads the shift from $A$ and the receivers with $W$ read it there, using the true complementary port when reconstructing $J$.

\section{A finite list argument}\label{app:list}

We give an alternative to the coupling and entropy calculation of Sections~\ref{sec:cross} and~\ref{sec:gap}.
We still use Section~\ref{sec:local}.
One could first discard atypical core tuples and then try to count rectangles as in Appendix~\ref{app:three}.
The three-row example shows why this loses control of the crossed pairs.
We first obtain a bound on an entire product of projections.

\subsection{A list on a Cartesian product}

Keep each $m=(C,X)$ with at least $N_L/(8\cdot2^{36n})$ left message completions and each $y=Y$ with at least $N_R/(8\cdot2^{12n})$ right message completions.
There are at most $2^{36n}$ and $2^{12n}$ projection values, respectively, so each removal costs at most $1/8$ in probability.

Fix $(A,B)$, and for each possible retained $m$ choose one retained witnessing $y_m$.
For every pair of message completions of $(m,y_m)$, record the left message and the tuple of all right ports except $Y$.
These records identify the message pair.
The left message determines $m$, hence the chosen $y_m$, and the full right port tuple identifies the right message.
For each fixed right remainder, the wires $I_C,I_X$ are fixed by this remainder and $(A,B)$.
The other left sink wires can distinguish at most $2^{132n}$ left messages.
There are at most $2^{156n}$ right remainders.
Dividing by the product of the completion thresholds bounds the number of possible $m$ by
\[
 \frac{2^{132n}2^{156n}}{N_LN_R/(64\cdot2^{48n})}=2^{\Delta+6}.
\]
Reversing sides, choose one witnessing $m_y$ for each $y$ and fix the left ports other than $C,X$.
Now $I_Y$ is fixed and the remaining right sink wires have budget $156n$.
This gives the same bound on $y$.
Hence the maximum primary list size $L_0$ on the full retained product is at most $2^{2\Delta+12}$.

\subsection{Six lists on a common set}

For each observation in~\eqref{eq:res} and~\eqref{eq:au}, include all target values of conditional probability at least $2^{-24\ell\Delta}$ given the observed tuple.
Use $\ell=3$ for~\eqref{eq:res} and $\ell=2$ for~\eqref{eq:au}, and an empty list for an unused observation.
Each list has size at most $2^{24\ell\Delta}$.
The expected negative log conditional probability of the true value is at most $\ell\Delta$.
For $\Delta>0$, Markov's inequality bounds the probability of missing it by $1/24$.
At $\Delta=0$ the conditional value is unique almost surely.

The remaining set $\Sigma$ of tuples $(C,X,Y,K)$ has probability at least $1-2/8-6/24=1/2$.
Each core tuple has probability at most $2^{264n}/(N_LN_R)=2^{\Delta-72n}$ by injectivity of the remaining port completions at fixed core.
Write $L_1,\ldots,L_6$ for the six maximum list sizes on $\Sigma$.
Then
\begin{equation}\label{eq:lists}
 |\Sigma|\ge 2^{72n-\Delta-1},\qquad
 \log_2 L_0+\sum_{j=1}^6\log_2 L_j\le 410\Delta+12.
\end{equation}
Here the six secondary lists contribute at most $24(5\cdot3+2)\Delta=408\Delta$.
Only these six lists require membership in $\Sigma$.
For example, if $(c,x,y_1,k)$ and $(c,x_2,y,k)$ survive, the triple $(c,x,y)$ is covered by the primary guarantee even when $(c,x,y,k)$ was discarded.
This distinction is what allows the next count.

\subsection{Counting with multiplicity}

Work within $\Sigma$ with the notation of Appendix~\ref{app:three}.
Name the six bounds $L_C,L_X,L_Y$ and $L_{AU},L_{BU},L_{CV}$ by the corresponding observations.
At fixed $k,w,c$, let $a_c,b_c$ be the numbers of distinct $A,B$ values in the slice.
Each $A$ comes from at most $L_0$ choices of $x$, by pairing all those choices with a single retained $y$.
Each $x$ has at most $L_Y$ partners in the slice.
Applying the reverse estimate to $B$ as well gives
\[
 t_c^2\le L_0^2L_XL_Ya_cb_c,\qquad
 \sum_c a_cb_c\le L_0a_{kw}b_{kw}.
\]
For the second bound, every cell at $c$ comes from a retained $(c,x)$ and a retained $y$.
Every distinct $c$ covering that cell gives a distinct triple in the primary list, even if the triple lies outside $\Sigma$.
It follows that
\[
 m_{kw}^2\le L_0^3L_XL_Yg_{kw}a_{kw}b_{kw},\qquad
 m_{kw}\le 2^{24n}L_C .
\]
The latter counts $X,Y$ first.
At fixed $w$ each $(A,U)$ can occur with at most $L_{AU}$ keys, and likewise for $(B,U)$ and $(C,V)$.
Thus the three sums over $k$ in Appendix~\ref{app:three} acquire the factors $L_{AU},L_{BU},L_{CV}$, respectively.
Multiplying the bounds on $m_{kw}^2$ and $m_{kw}$ and repeating the H\"older step gives
\[
 |\Sigma|^3\le 2^{215n}L_0^3\prod_{j=1}^6 L_j.
\]
The exponent $167+24+24$ includes the $X,Y$ and $C$ budgets.
Combining with~\eqref{eq:lists} gives
\[
 216n-3\Delta-3\le215n+3(2\Delta+12)+408\Delta,
 \qquad n\le417\Delta+39 .
\]
Apply this estimate to $m$ independent repetitions of the same code, regarded as one block of length $mn$ and deficit $m\Delta$.
Division by $m$ and passage to the limit give $n\le417\Delta$.
The entropy argument gives the stronger bound~\eqref{eq:strong}.

\section{Finite examples and verification}\label{app:checks}

\heading{Repeated points}
Ignore the syndrome for one field coordinate.
Fix $k,w$, hence the quadratic. Each $(x,y)$ determines the line $(d+x+y,e-xy)$.
The line determines the unordered pair via the sum and product of the roots.
There are eight singleton slices and 28 slices of size two.
Crossing the endpoint sets gives $8+28\cdot4=120$ pairs in only $8^2=64$ cells on the quadratic.
Each diagonal cell occurs eight times.
For $4n$ coordinates with $X=Y=0$, the two points reveal only the intercept vector.
Even with the syndrome some class of slopes has size at least $2^{12n-2n}=2^{10n}$.

\heading{A nonlinear change of abscissa}
At $n=1$, let the syndrome consist of the low two bits of the first slope in the polynomial basis.
In~\eqref{eq:field} replace $X$ coordinatewise by $\phi(X)=X^3+1$.
Cubing permutes the multiplicative group of order seven, and $\phi$ is nonaffine over the binary field.
The encoders that use $X$ in~\eqref{eq:field} all receive it directly.
Invert $\phi$ in the primary estimate of $X$ and in the $P_X$ recovery, and use $\phi(X)$ in the $P_C,P_Y$ recoveries.
This separates the evaluation points when $X=Y=0$, but makes them coincide at zero when $X=(1,1,1,1)$ and $Y=0$.

In the latter case, even the entire tuple entering $t_L$ can collide.
Take the intercept, $K$ and all five auxiliary ports zero.
Use slopes either zero or $(t^2,0,0,0)$.
Let $u$ denote the resulting 24-bit $C$, set $E_{P_C}=u$, and set the other private ports to zero.
Both changes are on the left.
Fill erased slope bits unspecified by the syndrome with zeros.
Both primary estimates of $C$ are then zero.
In the nonzero case, precisely $C$ and $P_C$ have incorrect estimates, each with XOR error $u$.
By~\eqref{eq:xor} that error is added to both slots of the affected row.
Thus $I_C=T_{P_C}=0$ on the left for both inputs, and all other left slots agree.
Changing the left decoder alone cannot help.

\subsection*{Scope of the finite checks}
The accompanying Python program \texttt{verify.py} compares the printed tables with its graph templates, expands the graphs, and checks reachability, depths and budgets.
It enumerates small binary examples of crossing, coupling, paired output wires and the shared mask.
It checks the field identities on all $8^6$ scalar inputs, the resampling example over $\F_8$, the nonlinear collision above, the binary recovery ranks in Section~\ref{sec:deliveries}, selected binomial sums, the decay and covering comparisons, and coefficients of entropy identities.
The examples isolate individual steps.
The general decoding and independence arguments, the estimate for arbitrary couplings, the existence of matrices and translations at every length, and the conclusions about closed regions are proved analytically.

\subsection*{Formalization}
The Lean~4 archive proves Theorem~\ref{thm:gap} and Lemmas~\ref{lem:pair} and~\ref{lem:lift} for the network in Table~\ref{tab:graph}.
The model permits separate nonlinear functions on outgoing relay edges. It lifts every coupling with the prescribed projection marginals to full messages.
The formal converse obtains $n\le22\Delta$ before deducing~\eqref{eq:gap}.
The sharper bounds~\eqref{eq:strong} and $2^{-n/24}$, the binary examples, the five-bit variant, the obstruction for short lists and the appendices are outside its scope.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the theoretical framework and proof strategy, reviewed and revised the manuscript and the Lean~4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean~4 formalization, verification scripting, and manuscript drafting.


\begin{thebibliography}{99}
\setlength{\itemsep}{6pt plus 1pt minus 1pt}

\bibitem{FF}
L.~R. Ford, Jr. and D.~R. Fulkerson,
\DOI{10.4153/CJM-1956-045-5}{``Maximal flow through a network,''}
\emph{Canadian Journal of Mathematics}, vol.~8, pp.~399--404, 1956.

\bibitem{LE11}
M.~Langberg and M.~Effros,
\DOI{10.1109/ALLERTON.2011.6120342}{``Network coding: Is zero error always possible?''}
in \emph{Proc. 49th Annual Allerton Conference on Communication, Control, and Computing}, 2011, pp.~1478--1485.
\href{https://arxiv.org/abs/1102.3162}{arXiv:1102.3162}.

\bibitem{LE20}
M.~Langberg and M.~Effros,
\DOI{10.1109/TIT.2019.2949803}{``The edge-removal problem's connections to the zero-error and $\delta$-dependence problems in network coding,''}
\emph{IEEE Trans. Inf. Theory}, vol.~66, no.~2, pp.~900--913, 2020.

\bibitem{Undirected}
M.~Langberg and M.~Effros,
\DOI{10.1109/ISIT45174.2021.9518243}{``Edge removal in undirected networks,''}
in \emph{Proc. IEEE Int. Symp. Inf. Theory}, 2021, pp.~1421--1426.
\href{https://arxiv.org/abs/2005.10315}{arXiv:2005.10315}.

\bibitem{Mergen}
G.~Mergen,
\href{https://www.gokhanmergen.com/agentic-information-theory/papers/network-coding-adder-relativization.html}{``An adder-relativization barrier for zero-error network coding and edge removal,''}
\emph{Agentic Information Theory}, 2026.
\href{https://www.gokhanmergen.com/agentic-information-theory/papers/network-coding-adder-relativization.pdf}{Public preview, Sec.~I-A}.

\bibitem{PW}
Q.~Peng and P.~Wu,
``Zero-Error Capacity in Directed Network Coding: Separation from Vanishing Error and Discontinuity under Edge Removal,''
Zenodo preprint, 2026.
\href{https://doi.org/10.5281/zenodo.25705540}{doi:10.5281/zenodo.25705540}.

\bibitem{KATW}
S.~Kamath, V.~Anantharam, D.~Tse, and C.-C.~Wang,
\DOI{10.1109/TIT.2016.2628797}{``The two-unicast problem,''}
\emph{IEEE Trans. Inf. Theory}, vol.~64, no.~5, pp.~3865--3882, 2018.
\href{https://arxiv.org/abs/1506.01105}{arXiv:1506.01105}.

\bibitem{WEL}
M.~F.~Wong, M.~Effros, and M.~Langberg,
\DOI{10.1109/ISIT.2015.7282479}{``On an equivalence of the reduction of $k$-unicast to 2-unicast capacity and the edge removal property,''}
in \emph{Proc. IEEE Int. Symp. Inf. Theory}, 2015, pp.~371--375.

\bibitem{Two}
anadim,
\href{https://github.com/anadim/information-theory/blob/afdd40a1ec3bff310383716546e023a02926839b/multi-user-channels/network-coding/manuscript/PAPER-NETWORK-CODING.md}{``Undecidable thresholds for noiseless multiple unicast and uncomputable capacities in noisy networks,''}
\emph{Information Theory} collection, Sec.~4, 2026.

\bibitem{Positive}
anadim,
\href{https://github.com/anadim/information-theory/blob/afdd40a1ec3bff310383716546e023a02926839b/multi-user-channels/positive-results/proofs/11-network-coding-positive.md}{``Network coding: Exact regions, probabilities of joint success, and shallow decision tests,''}
\emph{Information Theory} collection, Secs.~3.1 and~3.6, 2026.

\bibitem{KR}
T.~Kaced and A.~Romashchenko,
\DOI{10.1109/TIT.2013.2274614}{``Conditional information inequalities for entropic and almost entropic points,''}
\emph{IEEE Trans. Inf. Theory}, vol.~59, no.~11, pp.~7149--7167, 2013.
\href{https://arxiv.org/abs/1207.5742}{arXiv:1207.5742}.
\end{thebibliography}
\end{document}